\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,array,tabularx,booktabs,microtype}
\usepackage[textwidth=158mm,textheight=241mm,centering]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns}
\definecolor{ink}{HTML}{163656}
\definecolor{teal}{HTML}{006962}
\definecolor{rust}{HTML}{A64219}
\definecolor{wash}{HTML}{EFF6F5}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=ink,urlcolor=teal]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{30 December 2026}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem*{question}{Question}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Var}{\operatorname{Var}}

\newcommand{\atproof}[1]{\phantomsection\label{#1}}
\newcommand{\go}[2]{\hyperref[#1]{\ref*{#1}}\quad\hyperref[#2]{p.\,\pageref*{#2}}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\front}{\clearpage{\small\tableofcontents}\section*{Table of results}}
\newcommand{\tablehead}{\toprule\textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Result\ \ Proof}\\\midrule}
\newcommand{\setup}{\small\renewcommand{\arraystretch}{1.095}\setlength{\tabcolsep}{4pt}}
\newcommand{\openpaper}{\maketitle\advance\abovedisplayskip by -1pt\advance\belowdisplayskip by -1pt}
\newcommand{\Del}{\mathcal D}
\hypersetup{pdftitle={Optimal couplings from a sample}}
\title{Optimal couplings from a sample}

\newcommand{\emp}{\widehat p}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\cQ}{\mathcal Q}
\newcommand{\cF}{\mathcal F}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\KL}{D}
\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\barP}{\widehat P}
\begin{document}
\begin{abstract}
Among all procedures which preserve the marginals of every input law using at most \(N\) independent records, optimal transport on the empirical marginals is optimal at every law. We give the simultaneous result for all thresholds and ranks of a matroid, determine the worst dependence and characterize equality. With \(N\) observations in expectation we preserve the full marginals and come within \(C_d/N\) in total variation of a single population extremizer for every real threshold and rank, even for discontinuous laws. A hard limit of \(N^2\) suffices. Both powers are sharp. The algorithm uses polynomially many rank queries in expectation. The rate also holds under arbitrary feasible fixed finite linear constraints and Lipschitz choices of feasible laws. For two binary variables the optimal sequential constant is \(1/2\). Attaining it asymptotically under an additional cap \(M\) requires and suffices that \(M/N^2\to\infty\). The relative excess then decays with exponential rate \(\pi^2/2\) in \(M/N^2\). For general finite comparisons we characterize when a single almost surely terminating procedure attains every population optimum, including on unknown boundary faces.
\end{abstract}
\openpaper
\section{The observation budget}
Let \(P\) be an unknown joint law of \(d\) observations, each in a standard Borel space. A procedure may use independent rows of law \(P\) and private randomness. It returns one tuple whose \(i\)-th marginal must equal \(P_i\) for every \(i\) and every \(P\). The procedure may change the dependence. Write \(\barP_{N,i}\) for the empirical marginal of column \(i\) on \(N\) rows, and \(V_f\) for the maximum expected reward over couplings of specified finite marginals.

\begin{theorem}\label{main}
For every bounded measurable joint reward \(f\), the largest expected reward at \(P\) under a hard limit of \(N\) rows is
\begin{equation}\label{univ}
           \boxed{\qquad \E_P V_f(\barP_{N,1},\ldots,\barP_{N,d}) .\qquad}
\end{equation}
For fixed \(f\) one procedure attains this simultaneously at every \(P\). For a family of rewards one procedure attains all the bounds if and only if the \(N\)-row tables admit a measurable choice of common empirical optimizers. For countable families the existence of common optimizers on every table suffices.
\end{theorem}
For two columns and a transport cost, solve the assignment problem on the two columns and return a uniformly chosen matched pair. Even a procedure allowed to generate entirely new observations cannot improve its expected cost under the stated requirement. Independence between columns is unnecessary. With independent samples from separate marginal laws the same assertion holds, also at unequal sample sizes.
\front
{\setup
\noindent\begin{tabularx}{\textwidth}{@{}L{.31\textwidth}YL{.125\textwidth}@{}}
\tablehead
Arbitrary joint observations, hard budget&Universal optimality of empirical transport. The conditional marginals are forced on every file.&\go{main}{pmain}\\[4pt]
Arbitrary real scores with additional marks&Total variation \(O_d(B^{-1}+M^{-1/2})\) to a simultaneous extremizer at mean budget \(B\) and hard limit \(M\).&\go{realmat}{prealmat}\\[4pt]
Moving quantile intervals&Linear constraints on joint choices, with a bound independent of the number of defining inequalities at fixed slack range and dimension.&\go{cells}{pcells}\\[4pt]
Expected budget, finite linear constraints&All prescribed expectations, with \(O(1/N)\) total variation error from a Lipschitz choice of optimizer.&\go{adapt}{padapt}\\[4pt]
Two binary variables, union probability&Sharp losses under either budget and the exponential cost of imposing both.&\shortstack[l]{\go{binary}{pbinary}\\\go{caprate}{pcaprate}}\\[4pt]
Real scores on a matroid&One procedure for all thresholds and ranks. Sharp dependence extremes and equality criterion.&\go{rank}{prank}\\[4pt]
Finite input and output, compact promise&Criterion for sampling a common population optimizer at an unknown law. For a polyhedral promise only support inclusion is required.&\go{switch}{pswitch}\\[4pt]
Arbitrary bounded nonlinear rewards on finite tuples&One expected-budget procedure for all jointly attainable optima. Continuous records may be retained inside cells.&\go{joint}{pjoint}\\
\bottomrule
\end{tabularx}\par}
\subsection*{Two budgets give different inequalities}
Write \(A,B\) for binary observations. We want to maximize the probability of a one in at least one position, preserving the two probabilities of a one. The population optimum is the smaller of one and the sum of these probabilities. If \(A=B\) is a fair bit, the empirical sum on \(N\) rows fluctuates by order \(1/\sqrt N\). Theorem~\ref{main} makes the resulting loss unavoidable under a hard limit. Under an expected limit, one can decide most outcomes quickly and spend more observations on the undecided ones. Section~\ref{walk} gives the sharp answer and Section~\ref{adaptive} gives the construction for general constraints.

Expected batch transport plans are studied in \cite{Fatras,BDN,Jeon}. Those results concern the coupling averaged over batches and include geometric estimates for smooth sources. An empirical construction preserving population marginals on averaging was also used in \cite[Theorem 10]{Joint}. Here the admissible procedures are arbitrary. The requirement over all laws determines their feasible conditional probabilities. The fixed-size argument uses the classical completeness of the symmetrized sample \cite{Halmos}. The expected-size argument must allow zero probabilities on faces of the data simplex.
\clearpage
\section{The conditional constraint}
\begin{proof}[Proof of Theorem~\ref{main}]\atproof{pmain}
Pad a shorter computation to length \(N\), and average its output law over all permutations of the rows. This preserves its unconditional law. For each marginal event \(D\) subtract the empirical frequency of that event from its conditional probability under this symmetrized rule. Call the resulting symmetric function \(h\). It has zero expectation at every input law. On a fixed finite alphabet of rows \(z_1,\ldots,z_s\) this says that
\[
      \sum_{a_1+\cdots+a_s=N}\binom{N}{a_1,\ldots,a_s}
                  p_1^{a_1}\cdots p_s^{a_s}
          h(z_1^{[a_1]},\ldots,z_s^{[a_s]})=0 .
\]
Here \(z^{[a]}\) denotes \(a\) copies. Homogeneity extends the identity from probabilities to the whole positive orthant. Every coefficient vanishes. Taking the alphabet of the given table proves equality for that table and every marginal event.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\fill[wash,rounded corners=4pt](-.1,-.1) rectangle (14.7,4.84);
\node[ink] at (2.64,4.37){\bfseries Three observed rows};
\foreach \i/\l/\r in {1/a/u,2/b/v,3/a/w}{
 \pgfmathsetmacro{\h}{4.45-.97*\i}
 \draw[ink!45] (1.56,\h)--(3.73,\h);
 \node[fill=teal!15,draw=teal,circle,minimum size=6.4mm] at (1.56,\h){\(\l\)};
 \node[fill=rust!9,draw=rust,circle,minimum size=6.4mm] at (3.73,\h){\(\r\)};
}
\node[ink] at (2.64,.56){one coefficient of \(p_1p_2p_3\)};
\draw[ink,->,thick] (4.57,2.49)--(6.34,2.49);
\node[ink,align=center] at (5.45,3.09){average\\row order};
\node[ink] at (10.61,4.37){\bfseries Every admissible procedure};
\foreach \x/\a in {8.54/u,10.53/v,12.52/w}{
\node[rust] at (\x,3.67){\(\a\)};
\node[rust] at (\x,.57){\(1/3\)};}
\fill[teal!8] (7.58,1.93) rectangle (13.48,2.96);
\draw[ink] (7.58,.99) rectangle (13.48,2.96);
\draw[ink] (7.58,1.93)--(13.48,1.93);
\foreach \x in {9.55,11.52}{\draw[ink] (\x,.99)--(\x,2.96);}
\node[teal] at (7.15,2.47){\(a\)};\node[teal] at (7.15,1.46){\(b\)};
\node[teal] at (14,2.47){\(2/3\)};\node[teal] at (14,1.46){\(1/3\)};
\node[ink,fill=teal!8,inner sep=1.6pt] at (10.53,2.47){fixed row and column sums};
\node[ink] at (10.53,1.46){free coupling};
\end{tikzpicture}
\end{center}
The conditional law is therefore supported on the product of the observed marginal supports. Optimize on the finite table. A measurable maximizer is obtained by using labelled positions and the first maximizing vertex of a fixed polytope. For countably many objectives a common maximizing face, when nonempty, contains a vertex, and the same choice works. For necessity each table occurs with positive probability at some finite law. A conditional loss there cannot be recovered elsewhere. For independent files use a separate permutation and a separate homogeneous polynomial in each column. This also proves the statement about unequal sizes.
\end{proof}

The same proof replaces marginal probabilities by arbitrary linear requirements. If the expected output feature must equal \(P a\) for some input feature \(a\), the symmetrized law on a table must have feature mean \(\barP_N a\). For operator rewards in finite dimension the scalar proof applies to all quadratic forms. Thus any common empirical upper bound attained in Loewner order is attainable and optimal under the hard budget. A fixed-size constraint on observations does not force individual outputs to match moments which have only been prescribed in expectation.

\section{A sharp sequential comparison}\label{walk}
For a procedure preserving both binary marginals, loss means the difference between the optimal union probability and the one attained. Consider the worst loss over all joint binary laws. Let the budget \(N\) be a positive integer.
\begin{theorem}\label{binary}
The minimax losses for a hard bound \(N\) and for \(\sup_P\E_P T\le N\), respectively, are
\[
             2^{-N}\binom{N-1}{\lfloor (N-1)/2\rfloor}
                 \quad\hbox{and}\quad\frac1{2N}.
\]
Both worst cases occur at identical fair bits. Complementing the second bit gives the corresponding maximal agreement problem, with twice the displayed losses.
\end{theorem}
\begin{proof}\atproof{pbinary}
Put \(Z=A+B-1\), taking values \(-1,0,1\), and \(\mu=\E Z\). For the hard budget the loss by Theorem~\ref{main} is \((\E|\bar Z|-|\mu|)/2\). At fixed mean the two endpoints maximize this expression by convexity in each copy. For endpoints with positive probability \(p\ge1/2\) the loss is \(\E(1-2K/N)_+\), \(K\sim\Bin(N,p)\), decreasing in \(p\). Use reflection on the other half. At \(1/2\), sum the binomial difference
\[
           (1-2k/N)\binom Nk=\binom{N-1}k-\binom{N-1}{k-1}
\]
over \(k<N/2\). This gives the first answer.

For the sequential rule, on \(Z=0\) return the original row. Otherwise start a walk with the sign just observed. Ignore subsequent zero increments and stop at the first return to zero or at either of \(\pm N\). At the upper boundary return \(11\), at the lower boundary \(00\), and on return choose \(10,01\) equally. Conditional on nonzero increments let the up and down probabilities be \(p,q\). Let \(a,b\) be the probabilities of the two outer exits including the first step. For \(p\ne q\) and \(pq>0\) the elementary ruin formula gives
\[
             a=\frac{p-q}{1-(q/p)^N},\qquad
             b=\frac{q-p}{1-(p/q)^N},\qquad a-b=p-q .
\]
Indeed \((q/p)^{S_j}\) is a martingale for the walk \(S_j\); stop it on the relevant half interval after the first step. At equality \(a=b=1/(2N)\), and at deterministic signs use the evident limits. Thus both marginals are preserved. The conditional loss is \(\min(a,b)\le1/(2N)\). For \(p>q\) put \(t=p/q>1\) and use \((t+1)\sum_{j=0}^{N-1}t^j\ge 2N\) in the expression for \(b\).

The expected number of nonzero steps is \(N\) by the stopped first moment for nonzero drift, or the stopped second moment for zero drift. These stopping times are integrable by a geometric block bound. If \(r=\Prob(Z\ne0)>0\), the total expected number of original observations is \(1+r(N-1)/r=N\). If \(r=0\) it is one.

For the lower bound take \(A=B\) of parameter \(p\). For any procedure put \(Y=A'+B'\) on the output. Then \(\E_pY=2p\). The divergence of the stopped experiment at \(p+h\) from that at \(p\) is at most \(N\KL(\mathrm{Ber}(p+h)\Vert\mathrm{Ber}(p))\), by the log likelihood identity. Testing the entropy inequality with \(t h(Y-2p)\), dividing by \(h^2\) and taking \(h\to0\) gives
\[
          2t-\tfrac12 t^2\Var_p Y\le N/(2p(1-p)).
\]
Optimize at \(p=1/2\) to obtain \(\Var Y\ge1/N\). The loss there is half this variance.
\end{proof}
For \(d\) identical input bits and reward \(\min(k,Y)\) with \(Y\) the output count, the same calculation at \(p=k/d\) gives \(\Var Y\ge k(d-k)/N\). Since \(\Var Y\le d\,\E(k-Y)_+\), the loss is at least \(k(d-k)/(dN)\) for any expected-budget procedure. In particular a uniform improvement in the power of \(N\) in the next theorem is impossible.

\subsection*{How large a cap preserves the sequential constant?}
Write $L(N,M)$ for the binary minimax loss under both $\sup_P\E_PT\le N$ and $T\le M$, with positive integer budgets. The cap needed for the optimal leading constant differs from that needed for the order alone.

\begin{theorem}\label{caprate}
As $N\to\infty$, $2NL(N,M)\to1$ if and only if $M/N^2\to\infty$. In that case
\[
 \lim \frac{N^2}{M}\log\big(2NL(N,M)-1\big)=-\frac{\pi^2}{2}.
\]
\end{theorem}
\begin{proof}\atproof{pcaprate}
Take identical fair bits and let $S_j$ be their sign walk. Put $U=A'+B'-1$ for the output, so $U\in\{-1,0,1\}$. Under identical bits of success probability $(1+u)/2$ the mean of $U$ is $u$. Differentiating the finite stopped likelihood at $u=0$ gives $\E U S_T=1$, since each path has likelihood $\prod_{i\le T}(1+u(S_i-S_{i-1}))$. Also $\E S_T^2=\E T\le N$. The fair loss is $\E U^2/2$, so with $e=N\E U^2-1$ we have
\[
 0\le\E(S_T-NU)^2\le Ne .
\]
If $e<1/8$, the walk reaches absolute height $h=\lfloor N/2\rfloor$ by time $T$ with probability at least $1/(2N)$. Indeed $\Prob(U\ne0)\ge1/N$, and on that event failure to reach $h$ costs at least $N^2/4$ in squared discrepancy.

Fix $0<\epsilon<1/4$, let $a=\lceil\epsilon N\rceil$ and $l=N-2a$. From the first such hit, continue the walk, reflected if necessary, even beyond the decision. With conditional probability at least
\[
 \sin\big(\pi(h-a)/l\big)\cos(\pi/l)^M
\]
it stays strictly between $a$ and $N-a$ for the next $M$ steps. This follows by applying the killed walk to its positive sine eigenfunction bounded by one. The hit before or at $T$ is known at the hitting time, so the continuation uses fresh bits. On survival the terminal distance to all three possible values of $NU$ is at least $a$. Thus for all large $N$, also when $e\ge1/8$,
\[
 2NL(N,M)-1\ge c_\epsilon\cos(\pi/l)^M .
\]
This proves necessity and gives the logarithmic lower bound on letting $\epsilon\downarrow0$ after taking the lower limit.

For the upper bound cap the rule of Theorem~\ref{binary} at $M$, returning the original first row if still undecided. Its mean cost can only decrease. To check its marginals, compare throughout with returning the first row. Only a completed return to zero changes it. Reversing the signs up to this first return, keeping zero steps fixed, pairs paths of equal probability with opposite initial signs. Hence the fair choice at a return preserves both marginals even under the cap.

Let $r=\Prob(Z\ne0)>0$ and take the positive sign more likely or tied. The loss equals the probability of output $00$. The lower exit contributes at most $r/(2N)$. Each unfinished path starting negative has more negative than positive steps, so its probability is at most that under fair signs with the same $r$. Conditional on a negative first step in that fair model, let $H$ be the survival time from height one in $(0,N)$ with a hold of probability $1-r$. Then the loss is at most
\[
 \frac r{2N}+\frac r2\Prob(H>M-1).
\]
Reflection covers the other bias and $r=0$ costs nothing. Ignoring the upper barrier gives $\Prob(H>m)\le C/\sqrt{1+rm}$. For $k$ active steps the reflection principle gives $2^{-k}\binom{k}{\lfloor k/2\rfloor}$, and averaging uses the binomial lower tail below $rm/2$. Thus $r\le1/2$ costs at most $1/(2N)$ once $M/N^2$ is large.

For $r\ge1/2$ spend the first $N^2$ steps to get the bound $C/N$. From any surviving position the next $m$ steps have survival probability at most $C(1-r\Delta)^m$, where $\Delta=1-\cos(\pi/N)$. Indeed for the walk without holds the bound is $C\cos(\pi/N)^k$ at step $k$. For $k\le N^2$ this follows by enlarging $C$. Thereafter expand the constant function in the sine basis. Each coefficient has modulus at most two, and for $1\le j\le N/2$,
\[
 |\cos(\pi j/N)|^k\le\cos(\pi/N)^k
  \exp\{-\pi^2(j^2-1)k/(2N^2)\}
\]
by integrating $\tan x\ge x$, with reflection for the other indices. Summing and then averaging over the binomial number of steps proves the claim. With $m=M-1-N^2$ the normalized loss is at most $r+Cr(1-r\Delta)^m$. For $m\Delta$ large this increases on $[1/2,1]$ by differentiation, since $Cm\Delta(1-\Delta/2)^{m-1}\to0$. Hence the relative excess is at most $C\cos(\pi/N)^m$. The expansion of $\log\cos(\pi/N)$ proves sufficiency and the matching upper limit.
\end{proof}

\section{General linear constraints at an expected budget}\label{adaptive}
Write \(\Delta_s\) for the probability vectors on \(s\) input symbols and \(\Delta_m\) for those on \(m\) outputs. Let \(b\) be affine and put
\begin{equation}\label{fiber}
               \cQ(p)=\{q\in\Delta_m:Aq=b(p)\}.
\end{equation}
Assume \(\cQ(p)\) is nonempty for every input vector. This includes any number of prescribed marginals of a tuple, or linear observations of them. The unknown probabilities may be zero. All norms on probability vectors below are \(\ell^1\).
\begin{theorem}\label{adapt}
For any Lipschitz selection \(f(p)\in\cQ(p)\) there is a procedure drawing independent input symbols of law \(p\) and returning an output of law \(q(p)\) with
\begin{equation}\label{approx}
       q(p)\in\cQ(p),\qquad \|q(p)-f(p)\|_1\le C/N,
           \qquad \E_p T\le N,\qquad T\le C N^2 .
\end{equation}
The constant depends on the finite system and the Lipschitz bound. The procedure is uniform over the closed input simplex. It uses only finite tables, with polynomial work in \(N\) for each fixed system given evaluations of \(f\) and exact real arithmetic.
\end{theorem}
There is a distinction between \eqref{approx} and generating a bit of probability close to each coordinate. Even a small violation of a zero marginal can make the solution infeasible. We use a separate allowance for each possible output, determined by how much of that output the constraints permit.

\begin{proof}\atproof{padapt}
Set \(m_j(p)=\max_{q\in\cQ(p)}q_j\). Each \(m_j\) is nonnegative and concave by mixing feasible points. Choose a dyadic terminal size \(M\) and set \(\epsilon=M^{-1/2}\),
\[
                 u_j(p)=\min(\epsilon,m_j(p)).
\]
These functions remain concave. At each \(p\) there is a feasible \(R(p)\) satisfying
\begin{equation}\label{reserve}
            R_j(p)\ge u_j(p)/m,\qquad
                   \|R(p)-f(p)\|_1\le C_0\epsilon.
\end{equation}
Indeed the average of the \(m\) coordinate maximizers proves feasibility. The fixed matrix Hoffman bound \cite{Hoff} applied to the constraints with the extra lower bounds proves the distance assertion, since \(f(p)\) violates them by at most \(\epsilon/m\) each. One may choose a closest point by linear programming.

At dyadic sizes \(n\le M\), let \(p\) temporarily denote a table frequency vector. Specify lower masses for the outputs at that table by
\[
 L_{n,j}(p)=(f_j(p)-b_n)_+ +w_n u_j(p),\qquad
 w_n=\frac{n}{4m M}.
\]
These are used only for \(n<M\). At \(M\) use the full law \(R\). Define \(b_M=(C_0+1)\epsilon\) and, backwards,
\begin{equation}\label{band}
 b_n=b_{2n}+K\sqrt{\frac{\log(eM/n)}n}.
\end{equation}
Then \(R_j\ge(f_j-b_M)_++w_M u_j\). If \(f_j>b_M\) use the distance estimate and \(w_M u_j\le\epsilon\), and otherwise use the lower constraint.

We show that the average mass already assigned to each output on a uniform half-table is at most the proposed mass on the full table. Write \(p'\) for the half-table frequencies and \(\Del\) for averaging over the half. For \(\tau=b_n-b_{2n}\),
\[
 \Del(f_j(p')-b_n)_+\le(f_j(p)-b_{2n})_+
             + C_1\min(n^{-1/2},m_j(p))\,e^{-c_1n\tau^2}.
\]
Indeed the excess is bounded by \((|f_j(p')-f_j(p)|-\tau)_+\). Lipschitz continuity and the without-replacement Hoeffding inequality in each of the \(s\) coordinates give a tail \(C e^{-c n t^2}\) at deviation \(t\). Integrating gives the \(n^{-1/2}\) estimate. Alternatively \(m_j(p')\le2m_j(p)\) by concavity applied to the two halves, so the positive excess is bounded by \(2m_j(p)\) on the same exceptional event. This second estimate permits \(m_j(p)=0\).

Now \(\min(n^{-1/2},m_j(p))\le\sqrt{M/n}\,u_j(p)\). Choose \(K\) large enough that the error is at most \((w_{2n}-w_n)u_j(p)\) for all \(n\le M/2\), by \eqref{band}. Since \(\Del u_j(p')\le u_j(p)\), this proves the required inequalities.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[wash,rounded corners=5pt](-.08,-.16) rectangle (14.73,4.2);
\node[ink] at (3.86,3.74){\bfseries Assigned mass in colour at size \(n\)};
\node[ink] at (10.97,3.74){\bfseries Available at size \(2n\)};
\foreach \y/\a/\b/\c/\t in {2.59/1.69/1.48/.65/{average over half-files},1.08/2.27/1.85/1.03/{larger file}}{
\fill[teal] (.69,\y) rectangle ++(\a,.52);
\fill[ink!70] (.69+\a,\y) rectangle ++(\b,.52);
\fill[rust] (.69+\a+\b,\y) rectangle ++(\c,.52);
\draw[ink] (.69,\y) rectangle ++(6.18,.52);
\node[ink] at (3.78,\y-.33){\t};}
\draw[ink!25] (7.48,.21)--(7.48,3.79);
\node[teal] at (11.03,2.95){\(\displaystyle C_1\min\{m_j(p),n^{-1/2}\}\,e^{-c_1 n\tau^2}\)};
\draw[->,ink,thick] (11.04,2.55)--(11.04,1.86);
\node[ink] at (11.03,1.47){\(\displaystyle (w_{2n}-w_n)\min\{m_j(p),M^{-1/2}\}\)};
\node[align=center] at (11.05,.51){The allowance vanishes on a face\\where output \(j\) is impossible.};
\end{tikzpicture}
\end{center}
Each partial mass vector has sum at most one. If every \(f_j\le b_n\), the sum is at most \(m w_n\epsilon\le1\). Otherwise at least \(b_n\) has been removed from the total one and the added amount is at most \(\epsilon/4\).

At size one output the assigned masses and continue with the remainder. At size \(2n\), given that we have continued, draw from the differences \(L_{2n,j}-\Del L_{n,j}\) and the remaining undecided mass \(1-\sum_j L_{2n,j}\), normalized by \(1-\Del\sum_j L_{n,j}\). Use \(R\) at the last size. A zero denominator is never reached with positive probability. This is the reverse conditioning of \cite[Proposition 3]{NP}. Conditional on the unordered full table, the prefix is a uniform subtable. Induction shows that the final output law is \(R(\emp_M)\) conditional on the unordered terminal sample, imagining unused observations filled in. Thus \(Aq(p)=\E b(\emp_M)=b(p)\). The expected distance to \(f(p)\) is at most \(C_0\epsilon+L\sqrt{s/M}\) by \eqref{reserve} and the Lipschitz constant \(L\).

The probability of continuing at \(n\) is at most \(m b_n\), and the expected number of observations is at most
\[
    1+m\sum_{n<M\ {\rm dyadic}} n b_n\le C_2\sqrt M.
\]
For the last inequality, sum \eqref{band} in the opposite order and use \(\sum_{j\ge1}2^{-j/2}\sqrt{1+j}<\infty\). Choosing the largest dyadic \(M\) with \(C_2\sqrt M\le N\) proves \eqref{approx}. For smaller \(N\) use one observation \(i\) and any law in \(\cQ(e_i)\), increasing the constant. Hypergeometric averages take at most \((M+1)^s\) count vectors per stage. This accounts for the fixed-system qualification.
\end{proof}

\begin{cor}\label{joint}
Let \(\cF\) be any bounded family of rewards on the finite outputs. Suppose at every input law there is one feasible law maximizing them all. Then one expected-budget procedure attains all optima within \(C\|g\|_\infty/N\) for each \(g\in\cF\), preserving the prescribed expectations. In particular the rate applies to any finite multimarginal transport problem with an arbitrary joint cost.
\end{cor}
\begin{proof}\atproof{pjoint}
Every reward has a piecewise affine optimum value in \(p\). Only finitely many subdivisions are needed, even for an infinite family. To see this, add the normalization row to the constraint matrix. At every optimal solution there is a dual vector majorizing the reward and tight on its support. For a given set of tight columns, the right sides admitting an optimal solution there form their convex hull in normalized coordinates. There are only finitely many subsets of the columns. Subdivide the simplex using all these hulls pulled back by \(b\) and triangulate compatibly. Every value is affine on each simplex, since it is given there by a common dual plane for that reward, extending from the relative interior by closedness. Choose a common optimum at each vertex and interpolate. The result is a continuous piecewise affine selection, hence Lipschitz. Apply Theorem~\ref{adapt}.
\end{proof}
For full marginal constraints one may apply the result to finite measurable cells of general observations and then retain the observations themselves. Use only cell labels for decisions. An output cell in a column must already occur when the algorithm decides, since a positive mass requires \(m_j>0\) on the current table. In that column use the first occurrence of the chosen cell. Conditional on all cell labels the other columns of a row may carry information about its value within the cell. To keep its conditional law, use independent streams for the columns, or use the following construction with complete rows. 

Use the whole finite row label as the symbol in \emph{each} output coordinate, prescribing marginal \(p\) there. Charge only the corresponding cell of that symbol. Every cell coupling lifts by conditional sampling of the full labels, so the optimum is unchanged. Now taking the first occurrence of each selected full label preserves the correct within-label marginal by independence across rows. This also works if the same row is used several times.

\section{All thresholds and ranks of a matroid}\label{mat}
Let the input be real scores on the ground set \(I\) of a matroid of rank function \(r\), with \(d=|I|\). At threshold \(t\), put \(p_i=\Prob(X_i>t)\) and let \(A_t\) be the set above threshold in the output. Write
\[
    H_k(p)=\min_{S\subseteq I}\left(\min(k,r(S))+\sum_{i\notin S}p_i\right),
                 \qquad 1\le k\le r(I).
\]
For known marginals the sharp maximum of \(\E\min(k,r(A_t))\) is \(H_k(p)\), with one coupling for all \(t,k\) \cite[Sections 2--4]{Gamma}. The formula is just the rank bound cut off at \(k\).

\begin{theorem}\label{rank}
With a hard limit \(N\), one procedure attains all sharp values
\begin{equation}\label{rankvalue}
        V_{N,k}(t)=\E H_k(\emp(t))
\end{equation}
simultaneously at every joint law. Here \(\emp_i(t)\) is the observed fraction above \(t\). The values increase with \(N\). Among input laws with the given marginals, their simultaneous minimum is attained by a common uniform quantile for all coordinates, and their simultaneous maximum by a population extremizer. For \(v=H_k(p)\),
\begin{equation}\label{rankbound}
               0\le v-V_{N,k}(t)\le \frac12\sqrt{v(d-v)/N}.
\end{equation}
For each \(t,k\), equality \(V_{N,k}(t)=v\) at any finite size holds precisely when the input law itself is optimal there. For a uniform matroid of rank \(k\) and common binary input of probability \(k/d\), the loss is asymptotic to \(\sqrt{k(d-k)/(2\pi N)}\) for fixed \(0<k<d\).
\end{theorem}
\begin{proof}\atproof{prank}
For clarity, the known-marginal construction on a finite table is as follows. Present column masses in decreasing score order. Accept as much as possible into the matroid independence polytope. After each entire level the accepted total equals the untruncated cut value. Indeed each refusal makes a set containing that element tight. Tight sets persist and their union is tight by submodularity. All mass outside the union was accepted. Lay the accepted masses end to end and split at integer boundaries. The piece vector belongs both to the independence polytope with copies of each element parallel and to the partition matroid allowing one piece per unit interval. By matroid intersection integrality \cite{Edm}, decompose it into common independent sets. A full interval always contributes one piece. Thus the counts in each prefix lie on the adjacent integers to the accepted mass, and have that mean. Assign the selected scores and complete any unselected column from its residual masses divided by their sum. A prefix rank dominates the selected count. The upper cut bound forces agreement in expectation and hence almost surely at each level. This gives every truncation. It is a finite construction and handles ties, with deterministic tie breaking. Since every real threshold selects one of these prefixes, Theorem~\ref{main} proves \eqref{rankvalue}. Ignoring observations proves monotonicity.

For the minimum, \(H_k\) has decreasing differences in distinct coordinates. Indeed the increment in coordinate \(i\) is determined by the cheaper of the best cuts containing and excluding \(i\). Equivalently, its right derivative is zero if a minimizing set contains \(i\), and one otherwise. The largest minimizing set increases with the coordinates. To verify this, minimize \(r_k(S)-p(S)\) for \(r_k=\min(r,k)\). For \(p\le q\), intersect a minimizer at \(p\) with a minimizer at \(q\) and take their union at \(q\). Submodularity and \(p\le q\) show that both new sets still minimize. This proves the derivative assertion and the submodular lattice inequality by integration.

Hold all rows but one fixed. The objective as a function of the remaining row's threshold indicators is submodular. Its minimum at given marginals uses nested events. In fact order coordinates by decreasing inclusion probability. The marginal increments of a submodular function along the resulting chain give an affine minorant on every subset by diminishing returns, with equality on the chain. The common uniform quantile attains that minorant. Replace the independent rows one at a time. The same replacement works for every threshold and truncation.

The observed rows themselves, chosen uniformly, give a feasible empirical law. Thus population optimality of the input suffices for equality. Conversely choose a minimizing cut \(S\) at the population. Its affine value at \(\emp\) dominates the empirical minimum, and equality of expectations forces equality almost surely. For each binary row pattern of positive probability, a file repeating that pattern \(N\) times has positive probability. There the empirical optimum is the truncated rank of that pattern, which must therefore equal the cut. Integrate to obtain optimality of the input.

Finally choose \(0\le z\le p\) in the truncated independence polytope of total \(v\), using the greedy acceptance above. The vector with coordinates \(\min(z_i,\emp_i)\) remains feasible. For the estimate use the feasible vector \(z_i\min(1,\emp_i/p_i)\), taking zero for a zero denominator. Hence
\[
  v-\E H_k(\emp)\le\sum_{p_i>0}\frac{z_i}{p_i}\E(p_i-\emp_i)_+
     \le\frac1{2\sqrt N}\sum_i\sqrt{z_i(1-z_i)}
     \le\frac12\sqrt{v(d-v)/N}.
\]
Here the expected positive deviation is half the expected absolute deviation. For identical bits on the uniform matroid the empirical value is \(\min(k,dK/N)\), \(K\sim\Bin(N,k/d)\). The normal limit and bounded second moments of the standardized count give the stated asymptotic.
\end{proof}

Thus for all decreasing weights on the retained ranks, the same procedure maximizes its score in first-order stochastic order. Indeed the conditional survival is a nonnegative linear combination of the truncations, with coefficients the successive drops of the probabilities. This preserves the simultaneous scope of the known-marginal comparison. For finitely many levels Corollary~\ref{joint} also gives one expected-budget rule of loss \(O(1/N)\) for every truncation at every level.

\subsection*{When dependence in the input is constrained}
The same one-row argument orders the optimal values whenever each input threshold set increases in supermodular order. For instance, take independent rows of a permanental vector of transform \(\det(I+A\operatorname{diag}(s))^{-b}\), \(b>0\). Along a piecewise \(C^1\) path of inverses of nonsingular M-matrices with fixed diagonal and nondecreasing off-diagonal entries, \cite[D8]{Dep} gives just this order. Thus even after optimizing over all marginal-preserving procedures, every value \eqref{rankvalue} decreases weakly along the path. This includes cycles and increasing coordinate transformations.

For free matroids only the row count law is needed. Convolve it \(N\) times and apply \(j\mapsto\min(k,j/N)\). In the symmetric case the positive truncation in \cite[D9]{Dep} gives a subprobability on counts. Put the missing mass \(\epsilon\) first at zero and then at \(d\) to bracket the answer. Coupling each row by using the same retained count shows that the bracket has width at most \(d\epsilon\), uniformly in \(N\). This computation uses the count law only for evaluating the optimum. The construction returning the complete tuple uses the observed columns.

\section{An expected budget for all real thresholds}\label{real}
We now remove the dependence on the number of levels. Total variation is \(\sup_A|\mu(A)-\nu(A)|\). The comparison concerns the entire output tuple, including any additional information recorded with the scores.

\begin{theorem}\label{realmat}
Let each of the \(d\) columns be an arbitrary record carrying a real score. For every matroid on the columns there is one procedure preserving all record marginals at every joint law \(P\). If \(B,M\ge1\) are integer budgets, its observation count satisfies \(\E_PT\le B,\ T\le M\). For some coupling \(\pi_P\) attaining all population optima \(H_k(p(t))\) at once, its output law \(Q_P\) satisfies
\begin{equation}\label{strong}
              \boxed{\quad\|Q_P-\pi_P\|_{\TV}
                    \le C_d\big(B^{-1}+M^{-1/2}\big).\quad}
\end{equation}
In particular \(N\) observations in expectation suffice for loss \(O_d(1/N)\) simultaneously at all real thresholds and ranks, with a hard limit \(N^2\). One may take \(C_d=O(d^{14}\log(2d))\). The expected work is \(\mathrm{poly}(d)B\log(2B)\) with unit price for a comparison, a rank query and real arithmetic. The powers of both budgets are sharp already for two bits.
\end{theorem}
The two costs interact even when the procedure can use new independent randomness at no charge. On identical fair bits both lower bounds of Theorem~\ref{binary} apply to the same output. The differences of the union probabilities are lower bounds for total variation. The upper bound uses a general construction for marked observations. One difficulty is that a decision taken early cannot be withdrawn when a cut moves. We leave a small interval free at each cut and preserve enough mass to satisfy all the linear inequalities on the assignments that remain. A bound on the error of this construction must be independent of the number of rank inequalities.

\subsection{A finite set of allowed choices}
Give each score an independent uniform tie breaker, retaining it throughout. In each column sort from largest to smallest with ties broken by this variable. The population fraction ahead of a random observation in column \(i\) is a uniform variable \(u_i\) on \([0,1]\), including when the score has atoms. Partition this interval at finitely many endpoints, giving column \(i\) a label in a fixed finite set. Empty intervals are allowed. Write \(t_{ia}\) for the interval lengths. Write \(c\) for an allowed tuple of labels, possibly including an additional discrete decision. Give it a vector \(v_c\) recording a leading one, all its label indicators, and any additional fixed statistics. Write
\[
   \mathcal K=\operatorname{cone}\{v_c\},\qquad
   x=(1,(t_{ia})_{ia},\ldots)\in\mathcal K.
\]
We want a law with mean vector \(x\), preserving the full marked marginals. We can prescribe all tuple probabilities by using their indicators, or leave the choice of representation entirely free. Let \(m\) be the vector length. Give the cone in its linear span by linear inequalities \(F\ge0\), including the mass and label coordinates. Suppose
\begin{equation}\label{slack}
                   F(v_c)\in\{0\}\cup[1,W].
\end{equation}
Every finite system allows this normalization, with \(W\) possibly large. Only the range of positive slacks enters, even with exponentially many inequalities.

Allow the endpoints and \(x\) to depend on the unknown law. Require feasibility also on every empirical table. On a table a record has a rank interval of length \(1/n\), so cuts may divide records. Use the maximum distance over marginal distribution functions of the ordered scores, comparing all initial segments including those ending inside a tie. We may also include the differences of any fixed list of expectations of \([0,1]\)-valued functions of a whole row. Write \(s\) for the number of columns plus the size of this list. Assume all endpoints and all \(F(x)\) have Lipschitz constant at most \(A\ge1\) in this metric, on the tables and population laws together.

\begin{theorem}\label{cells}
In \eqref{strong} one can take \(\pi_P\) satisfying all label, statistic and marginal requirements, with
\[
       \|Q_P-\pi_P\|_{\TV}\le C\left(\frac{J^2}{B}+\frac{J}{\sqrt M}\right),
         \qquad J=m^2 W A\sqrt{\log(2s)} ,
\]
where \(C\) is absolute. The marginal record laws of \(Q_P\) are correct without error. At fixed sizes, if the parameters take linear work on sorted tables, the expected work is \(O(B\log(2B))\). The proof uses only sparse conic decomposition, computation of the largest violation and evaluation of the parameters.
\end{theorem}

\subsection{Removing a simultaneous error}
Write \(|y|\) for the mass coordinate. Suppose \(y\in\mathcal K\) is the vector of a given subprobability on tuples and \(F(y)\le F(x)+g\) throughout, \(g\ge0\). We can delete mass at most \(mg\) from that very subprobability, leaving \(y'\) with \(x-y'\in\mathcal K\).

Indeed for a representation with at most \(m\) terms subtract \(g\) from each weight, cutting off at zero. For every \(F\) the remaining value is at most \((F(y)-g)_+\), by \eqref{slack}. In general write the vector of weights as a convex combination of vertices of its polytope of representations of \(y\). These vertices have at most \(m\) positive entries by linear dependence. Perform the deletion in each and average. For an algorithm requiring only the vector \(y'\) one sparse representation suffices. This distinction will allow us to preserve assignments already returned.

\begin{proof}[Proof of Theorem~\ref{cells}]\atproof{pcells}
Attach to each column entry a divisible unit of mass, indexed by \(v\in[0,1]\). At size \(n\) this entry contributes \(1/n\) to its column marginal and has fractional rank \((j-1+v)/n\), where \(j\) is its position. In a larger table retain the same \(v\) and use the new position. We use \(v\) only to split measures. It is distinct from the tie breaker.

Fix a final dyadic size \(L\). At sizes \(n=1,2,4,\ldots,L\) take
\[
                  b_n=K\sqrt{\frac{\log(eL/n)}{n}},
          \qquad K=C_0 A\sqrt{\log(2s)}
\]
with a large absolute \(C_0\). Trim \(b_n/4\) from each end of every label interval, leaving the empty set if necessary. At a node we maintain a subprobability on marked tuples with assigned labels and vector \(y\). Its marginal in each column is bounded by the empirical mass on the divisible entries. To merge two independent child tables, first inherit half of each child's subprobability. At a leaf start with zero. The unused mass of each entry remains nonnegative since its weight has just been halved.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[wash,rounded corners=4pt](-.08,-.14) rectangle (14.65,4.2);
\node[ink] at (7.28,3.78){\bfseries One label in a column at two successive sizes};
\foreach \y/\a/\b/\w/\lab in {2.62/4.02/11.66/1.31/{child},1.22/4.51/12.07/.67/{parent}}{
\node[ink,anchor=east] at (1.61,\y){\lab};
\fill[white] (1.88,\y-.26) rectangle (13.96,\y+.26);
\fill[rust!18] (\a,\y-.26) rectangle (\b,\y+.26);
\fill[teal!35] (\a+\w,\y-.26) rectangle (\b-\w,\y+.26);
\draw[teal,very thick] (\a+\w,\y-.26) rectangle (\b-\w,\y+.26);
\draw[ink!60] (1.88,\y-.26) rectangle (13.96,\y+.26);
\draw[rust] (\a,\y-.4)--(\a,\y+.4) (\b,\y-.4)--(\b,\y+.4);}
\draw[ink,->,thick] (5.33,2.29)--(5.67,1.57);
\draw[ink,->,thick] (10.35,2.29)--(10.94,1.57);
\node[teal] at (7.87,.39){New assignments use only the inner interval.};
\end{tikzpicture}
\end{center}

\subsection*{The step at one node}
Keep track of two errors. Define
\[
 G=\max_F\big(F(y)-(F(x)-b_n)_+\big)_+ .
\]
Let \(E\) be the sum over columns of mass assigned outside the trimmed interval of its assigned label. Old assignments retain their labels when intervals move. We add new tuples without increasing either error.

Compute \(g=\max_F(F(y)-F(x))_+\le G\). Use the deletion argument on a sparse representation of \(y\), obtaining \(y'=y-z\) with \(z\in\mathcal K,\ |z|\le mg\). This is an auxiliary calculation. Keep all the old assignments. Decompose \(x-y'\) into at most \(m\) terms, and from each weight subtract
\[
                             b_n+Wmg+E,
\]
cutting off at zero. Write \(w\) for the vector to be added. Whenever \(F(w)>0\), the subtraction removed at least the displayed amount in this inequality. Since \(F(z)\le Wmg\), we have
\[
                         F(y+w)\le F(x)-b_n-E .
\]
Thus \(G\) cannot increase. For each label used, the unused mass in its trimmed interval is at least \(t_{ia}-b_n/2-y_{ia}-E\). Indeed any assigned mass there with another label is counted in \(E\). The last inequality for the label coordinate provides enough room. Take these portions in sorted order and couple them independently after normalization within each new tuple. This leaves \(E\) unchanged. The probability \(R_n\) still undecided satisfies
\begin{equation}\label{left}
                    R_n=1-|y+w|\le m(b_n+WmG+E).
\end{equation}
Keep the assigned labels on the portions in each column to compute \(E\) at later nodes. At the root complete the remaining mass by an arbitrary coupling of the unused marginals.

\subsection*{Accumulation of errors}
Let \(D\) measure the distance of a child of size \(n\) from its parent in the metric above. Every fractional rank moves by at most \(D\), by interpolating the masses strictly before and weakly before the entry. Every endpoint and \(F(x)\) moves by at most \(A D\). For absolute \(C,c_0>0\),
\begin{equation}\label{concent}
            \E(D-u)_+\le C s n^{-1/2}\exp(-c_0 n u^2),\qquad u\ge0 .
\end{equation}
Indeed given the unordered parent table, the child occupies a uniform half of the positions in each column. The signed prefix counts of membership are a simple walk conditioned to end at zero. Reflection at height \(h\) bounds the two-sided maximum probability by \(2\binom{2n}{n+h}/\binom{2n}n\le 2\exp(-h^2/(2n))\), by the product of the binomial ratios. Divide counts by \(2n\), take a union bound and integrate. For the extra bounded means apply Hoeffding's inequality to the difference of two independent halves before conditioning.

Write \(\delta=b_n-b_{2n}\). At the parent, each of \(G,E/m\) is at most its average over the two children plus twice the average of
\begin{equation}\label{overflow}
                         ((A+1) D-\delta/4)_+ .
\end{equation}
For \(G\) use linearity on inherited vectors and
\[
 (F(x_{\rm child})-b_n)_+-(F(x_{\rm parent})-b_{2n})_+
                      \le (AD-\delta)_+
\]
before taking the maximum. For \(E\), mass previously inside the trimmed interval can leave only from the two strips of width \eqref{overflow} at its ends. The child's assigned marginal is bounded by the uniform rank measure. There are at most \(m\) intervals in total. These arguments do not multiply the old errors by a constant.

Both errors start at zero. Since \(\delta\ge(1-2^{-1/2})b_n\), choose \(C_0\) so large that the expectation of the additional error at a merge is at most \(C K n^{-1/2}(n/L)^2\). Summing along the sizes gives
\begin{equation}\label{errors}
                         \E(G+E/m)\le C K/\sqrt L
                 \qquad\text{at every size.}
\end{equation}

To implement the rule, use the first child first. If undecided, generate an independent second child table and calculate both lists of masses, including all earlier assignments. At the parent choose among its new assignments and continuation, with their probabilities divided by the inherited undecided probability. At the root use the completion in place of continuation. To verify this recursion, imagine that all the data have been drawn and that a fair independent interchange at each node chooses which child is visited first. Given the two subtrees before that interchange, the probability measure already returned is the average of the child subprobabilities. Hence the normalization is correct, including when only one child could have continued. Interchanges may be omitted in the sampling order by independence if the merge is symmetric in the children. Use the sorted order of the entries to allocate portions, so that this symmetry holds. The unconditional completed law therefore has the required marginals.

The expected observations are at most \(1+\sum_{n<L}n\,\E R_n\le C'J\sqrt L\) by \eqref{left}, \eqref{errors} and convergence of \(\sum_{j\ge1}2^{-j/2}\sqrt{1+j}\). Only the column lists of assigned portions and their labels, and the vector of the total assignments, are needed for later merges. At fixed sizes each trimmed boundary splits at most one interval per column, and taking a prescribed mass splits at most one further interval. Thus a subtree on \(n\) entries uses \(O(n)\) intervals in its resulting lists, and \(O(n\log(2n))\) work with merging of sorted arrays. Summing this cost on doublings gives \(O(J\sqrt L\log(2L))\) in expectation at fixed sizes.

\subsection*{Comparison at the population}
The expected supremum distance from the empirical to the population functions is \(O(\sqrt{\log(2s)/L})\), also for the finite extra means. Compare with an independent table by Jensen's inequality and integrate the two-half tail capped at one. The population rank of an entry differs from its fractional rank by at most this supremum distance, almost surely. Thus the expected mass outside the assigned population labels is bounded by \(\E E+O(m K/\sqrt L)\), using the same strip argument without trimming at the population.

In the unconditional law discard the completion and all incorrectly labelled tuples. The removed mass is \(O(J/\sqrt L)\) by \eqref{left}. The vector \(y_0\) left satisfies
\[
                   F(y_0)\le F(x_{\rm pop})+\E G+O(K/\sqrt L)
\]
simultaneously, by nonnegativity on removed assignments and the Lipschitz bound. Now apply the deletion argument to the \emph{given} subprobability on label tuples, reducing marked mass proportionally within each. The cost is \(O(mK/\sqrt L)\). The residual vector is in the cone. Each remaining marked marginal is dominated by its population law. For each column and label the residual marginal mass equals the sum of the missing tuple amounts requiring that label in any representation of the residual vector. Divide that residual measure proportionally among those tuples and couple independently within each tuple. This gives the asserted \(\pi_P\), retaining a common submeasure of mass at least \(1-CJ/\sqrt L\). This last comparison does not enter the algorithm. For explicit choices one may take \(C_0=2^{12}\) and \(C'=2^{26}\). Indeed the two tail bounds above give \(\Prob(D>t)\le4s e^{-nt^2/2}\). In \eqref{overflow} the cutoff in \(D\) is at least \(b_n/(32 A)\), so the extra error in either estimate is bounded in expectation by \(K n^{-1/2}(n/L)^2\) by direct integration. The resulting geometric sum is less than \(4K/\sqrt L\) for each error, and \(\sum_{j\ge1}2^{-j/2}\sqrt{1+j}<20\). Choose the largest dyadic \(L\le M\) with \(C'J\sqrt L\le B\), using a single unmodified row for small \(B\). This proves the bound.
\end{proof}

\subsection{Where the intervals end for a matroid}
\begin{proof}[Proof of Theorem~\ref{realmat}]\atproof{prealmat}
Use one label for each unit interval of accepted mass in the proof of Theorem~\ref{rank}, and one for unused entries. A tuple assigns each unit interval once and the receiving columns form a basis. The finite marginal feasibility follows from the same matroid intersection. What needs proof is that the labels within a column are consecutive and that their endpoints move sufficiently little. Small changes in many individual scores need not be small in total variation.

For an initial segment of the common decreasing order write \(x\) for the vector of masses in that segment. Include the empty and full segments. At truncation \(k\) put
\[
 C_{ik}(x)=\min_{S\ni i}\big\{\min(k,r(S))+x(I\setminus S)\big\},
        \qquad D_{ik}(x)= C_{ik}(x)-H_k(x).
\]
Then the end of the portion of column \(i\) accepted through bin \(k\) is
\begin{equation}\label{ends}
                  e_{ik}=\inf_{\text{initial segments}}\big\{x_i+D_{ik}(x)\big\}.
\end{equation}
To see this, on a finite table traverse the entries one at a time, breaking ties by their tags. Move linearly through each entry. The truncated greedy construction accepts the same masses as the original until the total reaches \(k\), and none thereafter. The accepted total is \(H_k\) throughout. Until the first minimizing cut containing \(i\), every increment at \(i\) is accepted. Thereafter none is, by monotonicity of the largest minimizing cut. Thus the accepted entries at \(i\) form an initial interval of its own ranks.

Until this first contact \(D_{ik}\) decreases at unit speed in coordinate \(i\) and is nonincreasing in the others. Indeed, for an increase of another coordinate take a cheapest cut containing \(i\) and a cheapest unrestricted cut at the increased vector. Their union still contains \(i\). The submodular intersection and union inequality bounds the change of \(C_{ik}\) by the change of \(H_k\). Explicitly, for \(x\le y\), use the intersection at \(x\) and the union at \(y\) to get \(H_k(x)+C_{ik}(y)\le C_{ik}(x)+H_k(y)\). Thus \(x_i+D_{ik}\) decreases weakly up to contact and is \(x_i\) afterwards. Contact occurs by the full table. Even within a single entry the minimum is attained at an endpoint. If the entry is at \(i\), use the left endpoint when it crosses contact, and otherwise use the right. This proves \eqref{ends}.

Each endpoint therefore has Lipschitz constant at most \(2d+1\) in the supremum metric, regardless of how many scores occur. Apply \eqref{ends} also at the population, with the uniform tie breakers. Empirical profiles converge uniformly, so the ordered endpoints persist, and the lengths admit a distribution on the allowed tuples by closedness of their finite convex hull. At any threshold \(t\) the total in the first \(k\) bins above \(t\) is
\[
                    \sum_i\min\{p_i(t),e_{ik}\}=H_k(p(t)).
\]
Indeed this holds on every finite table, and both sides converge uniformly. This argument can use a sequence of tables with uniform errors tending to zero by the expectation estimate above. The endpoints on a sorted table are obtained in one scan at fixed \(d\).

Every realization with the prescribed labels has an independent set of the first \(k\) receiving columns. Hence its truncated rank above \(t\) is at least the number among these above \(t\). The last display gives the upper bound in expectation, so equality holds at every \(t,k\) under \emph{any} coupling satisfying the label conditions. Apply Theorem~\ref{cells} to the cone below and then forget the tie breakers.

\subsection*{Polynomial dependence on the number of columns}
Here \(m=1+d(r(I)+1)\). Write \(a\) for the mass and \(z_{ij}\) for the mass of column \(i\) assigned bin \(j\), with label zero for an unused column. In addition to nonnegativity and the equations for the column and positive bin totals, all equal to \(a\), use
\begin{equation}\label{rankcone}
                a\,r(S)-\sum_{i\in S,\ j>0}z_{ij}\ge0
                          \qquad(S\subseteq I).
\end{equation}
These constraints describe the cone by matroid intersection on the positive bins. Condition \eqref{slack} holds with \(W=d\). Each interval length has Lipschitz constant at most \(4d+2\). In \eqref{rankcone} the sum at each \(i\) is the single endpoint \(e_{i,r(I)}\), so \(A=O(d^2)\) suffices. Hence \(J=O(d^7\sqrt{\log(2d)})\).

Here are details that avoid enumerating tuples or inequalities. The largest violation in \eqref{rankcone} for a residual of nonnegative mass is found by minimizing a submodular function \cite{Sch}. The same method evaluates the cut formula and its constrained version in \eqref{ends}, with truncated rank. It remains to decompose any cone vector \(u\) of positive mass into at most \(m\) terms. Find a tuple \(v\) on the smallest face containing \(u\). Subtract \(\theta v\), where
\[
                     \theta=\min_{F(v)>0} F(u)/F(v).
\]
This is positive and imposes one more independent tight equality unless the residual vanishes. To compute it, start at \(|u|\), test \(u-\theta v\) and choose a most violated inequality on failure. Replace \(\theta\) by the ratio for this inequality. On consecutive failures the positive integer denominators strictly decrease. Indeed the line giving the minimum slack at the previous parameter is zero at the new one. A line now strictly below it must have smaller denominator since the parameter decreased. There are at most \(d\) failures.

For completeness, a tuple on the required face can itself be found by a polynomial number of rank operations. Record all zero labels of \(u\) and a maximal chain of tight sets in \eqref{rankcone}, including the empty and full sets. Find the chain by testing insertions between consecutive sets. Force one new element in and another out and minimize the slack on that interval, trying all such pairs. A gap admitting no insertion cannot be split by any tight set, by closure under union and intersection. Thus each tight set is a union of blocks of the chain. The selected column totals on the blocks are fixed by the chain and force equality on every tight set.

Delete forbidden positive labels and use the direct sum of the successive matroid minors along the chain, with parallel copies for bins. Its bases are precisely the bases saturating the chain, by the definition of contraction. Intersect with the partition matroid on bins, requiring a common set of full size. A zero unused label forces selection of that column. Before taking parallel copies, contract the set of required columns in the direct sum and add it back as a free summand. Its independence follows from feasibility. Now ordinary matroid intersection suffices. An admissible basis exists since \(u/|u|\) has a representation and each tuple of positive weight meets all the tight conditions. The procedure gives a tuple on the smallest face. It uses polynomially many arithmetic operations and oracle calls. This proves the claimed dependence throughout the construction.

\end{proof}

The total variation conclusion also controls any later joint test taking values in \([0,1]\) against the same extremizing law, including tests on the unused marks. For the largest continuous increasing family containing the rank tests in \cite[Theorems 4 and 5]{Joint}, this compares with each test's own optimum. Indeed, on a finite grid its ordered increments are nonnegative combinations of truncated counts. Bounded continuous tests follow by clipping and approximation. One can equally test all quadratic forms of a matrix payoff satisfying the same scalar condition, with \(0\le F\le I\). The error in Loewner order is then at most the right side of \eqref{strong} times \(I\).

\section{When the population optima are attainable}\label{faces}
Consider a compact set \(D\subseteq\Delta_s\) of possible input laws. Assume \eqref{fiber} feasible on \(D\) and fix an arbitrary family \(\cF\) of real rewards on the \(m\) outputs. At \(p\) let \(\cQ^*(p)\) be the feasible laws maximizing every reward separately. When nonempty put
\[
  M_j(p)=\max_{q\in\cQ^*(p)}q_j,\qquad J(p)=\{j:M_j(p)>0\}.
\]
In this section one may use an arbitrary almost surely finite number of observations. There is no uniform cost promise.
\begin{theorem}\label{switch}
One procedure returns a common population optimizer at every \(p\in D\) if and only if \(\cQ^*(p)\ne\varnothing\) throughout and there are \(c>0\), an integer \(l\ge1\), with
\begin{equation}\label{condition}
   q\in D,\ j\in J(q)\quad\Longrightarrow\quad
   M_j(p)\ge c\left(\prod_{i\in\supp q}p_i\right)^l\qquad (p\in D).
\end{equation}
For a finite union of compact polytopes the last condition reduces to
\begin{equation}\label{support}
      \supp q\subseteq\supp p\quad\Longrightarrow\quad J(q)\subseteq J(p).
\end{equation}
In particular the labels in the test are those possible under \emph{some} common optimal law, even if a proposed algorithm uses only some of them.
\end{theorem}
\begin{proof}\atproof{pswitch}
Write \(v_g(p)\) for the optimum for reward \(g\). It suffices to retain finitely many rewards. Indeed the maximum face for each reward at any feasible right side is the intersection of the fibre with the coordinate face on its possible optimal labels. To see this, average optimal witnesses for those labels. A small multiple of any feasible vector on the labels can be subtracted from this average, and optimality then forces that vector to be optimal. Equivalently the possible support sets are precisely those whose columns have a common tight dual majorant for the reward and which admit positive weights at that right side. There are only finitely many collections of supports admitting a tight majorant. Retain one reward for each such collection that occurs. Hence we can use the lifted columns
\[
              a_j=(A_j,(g_j)_{g\ {\rm retained}}),\qquad
              z(p)=(b(p),(v_g(p))_{g\ {\rm retained}}).
\]
The feasible representations of \(z\) in \(\co\{a_j\}\) are exactly the common optimal laws. The map \(z\) is continuous piecewise affine by finite linear programming.

Suppose a procedure outputs a law \(R(p)\) in this fibre. Each label \(i\) with \(R_i(q)>0\) occurs after some finite word of symbols in \(\supp q\), with positive conditional probability. Its probability at \(p\) is thus at least a positive constant times a power of the product in \eqref{condition}. Choose the smallest constant and largest exponent for the finitely many positive labels of \(R(q)\). By reducing the constant, this gives
\(R(p)\ge t R(q)\) coordinatewise for \(t\) equal to the resulting lower bound. Replacing the submeasure \(t R(q)\) by \(t\) times any other representation of \(z(q)\) preserves \(z(p)\). This proves \eqref{condition} for each \(j\in J(q)\). To make the constants uniform choose one \(q\) per support and possible label. There are only finitely many such pairs.

Conversely the maximum weight of column \(j\) in a representation is a continuous piecewise affine function of \(z\) on the column hull. Subdivide the hull so all those functions are affine on each cell and triangulate compatibly. At each vertex choose the average of the \(m\) coordinate maximizers and interpolate to get a continuous selection \(R\) with \(R_j\ge M_j/m\). Thus every coordinate and its complement have polynomial lower bounds on every input support on which they can be positive, using the sum of the other coordinates for the complement. Simulate an input probability coin by checking one observed symbol. The compact-domain theorem of Paes Leme and Schneider \cite[Theorem 5.2]{PS} gives a coin for each \(R_j\). Indeed the product over positive input probabilities dominates the face product in that theorem, whose extra factors \(1-p_i\) are at most one. Choose a uniform label, accept on its coin and repeat on rejection. This simulates \(R\), with \(m\) attempts in expectation. The invoked theorem is a simulation existence result, without a polynomial running time claim.

Clearly \eqref{condition} implies \eqref{support}. Under \eqref{support} and the polyhedral assumption, subdivide \(D\) into finitely many polytopes of affinity of all \(M_j\). For fixed \(I=\supp q\) and \(j\in J(q)\), wherever \(M_j\) vanishes some \(p_i\), \(i\in I\), vanishes. Subdivide further so \(\min_{i\in I}p_i\) is affine. At the finitely many vertices \(M_j\ge c\min_{i\in I}p_i\) for some common \(c>0\), hence throughout. This implies \eqref{condition} with \(l=1\).
\end{proof}

Already for the two binary variables, a promise that their probabilities of one sum to at most one leaves a difficulty. The event \(00\) has positive probability at any optimum when the sum is strictly less than one. When the sum equals one, it is forbidden. Both cases can occur with all four input rows of positive probability. Thus even on a region where the value is affine, exact population optimality may be impossible. The support criterion tests this additional constraint.

\begin{question}
What is the sharp dependence on \(d\) in the total variation distance to the simultaneous optimal laws, at an expected budget \(B\) without a hard limit?
\end{question}
The proof controls all rank inequalities at once but charges the full dimension in the deletion step, then again when assigning fresh mass. Even the free matroid allows every rank boundary to move.

\par\medskip\noindent\textbf{Companion proofs.}
The source archive includes the cited arguments in \texttt{anc/proofs}.
The file names use the bibliography keys \texttt{Gamma}, \texttt{Joint}, \texttt{Dep}. The file for Dep contains Sections 7 and 8.


\begin{thebibliography}{99}
\bibitem{BDN} S. Bo\"it\'e, J. Delon and K. Nadjahi, \href{https://arxiv.org/abs/2605.12174}{Expected batch optimal transport plans and consequences for flow matching}, 2026.
\bibitem{Dep} E. Ercan, \emph{Dependence edits, joint risk and mixed determinants}, Sections 7--8, 2026.
\bibitem{Edm} J. Edmonds, Submodular functions, matroids, and certain polyhedra, Combinatorial Structures and Their Applications (1970), 69--87.
\bibitem{Gamma} E. Ercan, \emph{Joint optimization under unknown dependence}, manuscript, 2026.
\bibitem{Joint} E. Ercan, \emph{Which joint objectives can be optimized from marginals?}, manuscript, 2026.
\bibitem{Fatras} K. Fatras, Y. Zine, S. Majewski, R. Flamary, R. Gribonval and N. Courty, \href{https://arxiv.org/abs/2101.01792}{Minibatch optimal transport distances, analysis and applications}, 2021.
\bibitem{Halmos} P. R. Halmos, \href{https://doi.org/10.1214/aoms/1177731020}{The theory of unbiased estimation}, Ann. Math. Statist. \textbf{17} (1946).
\bibitem{Hoff} A. J. Hoffman, \href{https://nvlpubs.nist.gov/nistpubs/jres/049/4/v49.n04.a05.pdf}{On approximate solutions of systems of linear inequalities}, J. Res. Nat. Bur. Standards \textbf{49} (1952), 263--265.
\bibitem{Jeon} J. Jeon, \href{https://arxiv.org/abs/2612.01230}{Sharp error asymptotics for expected batch optimal transport plans: the semidiscrete case}, 2026.
\bibitem{NP} S. Nacu and Y. Peres, \href{https://arxiv.org/abs/math/0309222}{Fast simulation of new coins from old}, Ann. Appl. Probab. \textbf{15} (2005), 93--115.
\bibitem{PS} R. Paes Leme and J. Schneider, \href{https://arxiv.org/abs/2202.07216}{Multiparameter Bernoulli factories}, 2022.
\bibitem{Sch} A. Schrijver, \href{https://doi.org/10.1006/jctb.2000.1989}{A combinatorial algorithm minimizing submodular functions in strongly polynomial time}, J. Combin. Theory Ser. B \textbf{80} (2000), 346--355.
\end{thebibliography}
\end{document}